\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Two elliptic points for each subfield},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Two elliptic points for each subfield}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We transfer a Diophantine representation from an intersection
of subfields to subrings of a number field.
Each subfield requires a curve retaining positive rank in
the top field, and the source requires integer witnesses
on true inputs and a leading coefficient condition.
An injective polynomial records a whole tuple of localised
integers, so two elliptic points suffice to compare it with
its conjugates for each subfield.
Sharing one scale gives a cost of \(2r+1\) witnesses for
\(r\) subfields.
For orders in quartic fields containing a quadratic field
we obtain fifteen witnesses using Sun's published integer input.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

The representation theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} settled the original decision
problem. Poonen~\cite{Poonen80} used rank stability of
elliptic curves to define rings of integers in extensions.
Koymans and Pagano~\cite{KP22} obtained undecidability over
rings of integers of number fields, and Zywina~\cite{Zywina78}
proved rank stability for suitable curves in every quadratic
extension. We ask how many quantified variables such a
transfer costs. Sun~\cite{Sun21} gives ten integer variables
with one nonvanishing condition. The preprint of Sun and
Xie~\cite{SX} gives five unrestricted ones. We keep the
resulting bounds separate.

\begin{definition}
A representation over \(A\) with \(n\) witnesses tests an
input \(e\in\mathbb N\) by the existence of an element
of \(A^n\) satisfying the stated polynomial equation and
any explicit side condition. In a simultaneous representation
the polynomial is independent of the subring.
\end{definition}

The constructions in Figure~\ref{fig:sub81} start with
different numbers of witnesses but use the same last step.

\begin{restated}{th:fields81}
Let \(S\) be a finite set of rational primes, possibly empty,
and put \(A_L=\mathcal O_L[S^{-1}]\) for each number field \(L\).
Let \(K_1,\ldots,K_r\) be subfields of a number field \(F\),
with \(r\ge1\) and \(K=\bigcap_i K_i\). For each \(i\) suppose
an elliptic curve over \(K_i\) has the same positive rank
over \(K_i\) and \(F\).
Suppose \(D\subseteq\mathbb N\) is represented over \(A_K\)
by a single integer polynomial with \(n\ge1\) witnesses,
positive degree in its last witness and leading coefficient
\(d(e)\) depending only on the input and never zero there.
One may also require a given integer polynomial in the input
and witnesses to be nonzero. Assume every affirmative input
admits ordinary integer witnesses meeting all requirements.

Then a single integer polynomial with \(n+2r+1\) witnesses
and no side condition represents \(D\) simultaneously over
all unital subrings \(R\subseteq A_F\) with fraction field \(F\).
Affirmative inputs have witnesses in \(R\cap\mathcal O_F\).
The construction is effective given the curves. When every
\(F/K_i\) is quadratic the curves can be found effectively
from the fields alone.
\end{restated}

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=3.3em,row sep=1.3em]
 {\Z:\ 10,\ x_{10}\ne0}\arrow[r,"{+2}"]&
 {\mathcal O_K:\ 12}\arrow[r,"{+3}"]&{R:\ 15}\\
 {\Z:\ 5}\arrow[r,"{+2}"']&
 {\mathcal O_K:\ 7}\arrow[r,"{+3}"']&{R:\ 10}
\end{tikzcd}
\caption{Orders in quartic fields containing a quadratic field
\(K\). The first step uses the integer lifts from the
compression argument of the companion manuscript.
The lower row uses the five-variable preprint.}
\label{fig:sub81}
\end{figure}

For example let \(F=\Q(\sqrt[4]{2})\) and \(K=\Q(\sqrt2)\).
Eisenstein's criterion at two gives \([F:\Q]=4\),
hence \([F:K]=2\). With \(n=12,r=1\) the target count
is \(11+1+2+1=15\). The same equation works over
\(\Z+11\mathcal O_F\) and \(\Z+17\mathcal O_F\).
The source representations and multiplier estimates are
specified in the companion manuscript~\cite{Full56}.
\section[Three more witnesses in a quadratic step]{A polynomial code for localised integers and descent through several subfields}
\label{sec:fields81}

The third elliptic point of Section~439 of~\cite{Full56} can be
removed. The two remaining points compare a single polynomial
value with its conjugates. We first prove that this value
determines the full tuple. We can then use several curves
in parallel, with a common scale and one coordinate for all their square
roots. This permits descent to the intersection of subfields
even if no single curve is known to keep its rank from that
intersection to the top field.

\begin{theorem}\label{th:fields81}
Let \(S\) be a finite set of rational primes, possibly empty,
and put \(A_L=\mathcal O_L[S^{-1}]\) for each number field \(L\).
Let \(K_1,\ldots,K_r\) be subfields of a number field \(F\),
with \(r\ge1\) and \(K=\bigcap_i K_i\). For each \(i\) suppose
an elliptic curve over \(K_i\) has the same positive rank
over \(K_i\) and \(F\).
Suppose \(D\subseteq\mathbb N\) is represented over \(A_K\)
by a single integer polynomial with \(n\ge1\) witnesses,
positive degree in its last witness and leading coefficient
\(d(e)\) depending only on the input and never zero there.
One may also require a given integer polynomial in the input
and witnesses to be nonzero. Assume every affirmative input
admits ordinary integer witnesses meeting all requirements.

Then a single integer polynomial with \(n+2r+1\) witnesses
and no side condition represents \(D\) simultaneously over
all unital subrings \(R\subseteq A_F\) with fraction field \(F\).
Affirmative inputs have witnesses in \(R\cap\mathcal O_F\).
The construction is effective given the curves. When every
\(F/K_i\) is quadratic the curves can be found effectively
from the fields alone.
\end{theorem}

For a single step this saves one witness in
Theorem~439.1 of~\cite{Full56}. The simultaneous version does not
iterate the individual transfers. Its positive instances need
ordinary integer witnesses only for the original representation.

\subsection{Recovering a tuple from one polynomial}

For fixed \(b\ge1\) let \(\mathcal I_{b,S}\) be the union of
\(A_L^n\) over number fields \(L\subset\overline{\Q}\) of
degree at most \(b\). The field containing a tuple may
depend on the tuple.

\begin{lemma}\label{lem:code81}
An effective integer polynomial is injective on
\(\mathcal I_{b,S}\). Given distinct odd primes \(q_1,q_2\)
outside \(S\), one can choose a polynomial \(J\) with this
property, congruent to one modulo \(q_1q_2\), for which \(J^2\)
is also injective there.
\end{lemma}
\begin{proof}
Use the absolute logarithmic height \(h_0\) and the mass
\(\mu_S\) of Section~388 of~\cite{Full56}. They are unchanged
by extension of the field of computation. From the multiplier
construction of Section~431 of~\cite{Full56}, with degree bound
\(b\), take a nonvanishing integer polynomial \(M\) satisfying
\[
        \mu_S(M(\mathbf z))>4(1+\textstyle\sum_i h_0(z_i)).
\]
Write \(M=M(\mathbf z)\) and \(U=\sum_{i=1}^n z_iM^{i-1}\).
Put \(B=b^2,\ l=1+|S|,\ C=4(n+1)^2\). Choose a positive
integer \(a\) such that
\[
 a>4l(BC+1),\qquad \varphi(a)<a/(16Bl),
\]
all of whose prime factors exceed \(B+1\) and lie outside \(S\).
A sufficiently long product of distinct such primes works
by divergence of the sum of reciprocals of the primes.
No bound on the size of the resulting polynomial is intended.

Consider two tuples with \(M^a+U=(M')^a+U'\), using primes
on symbols for the second tuple. Work in the compositum
of their fields of degree at most \(B\). Interchanging the
tuples if necessary, take \(H=h_0(M)\ge h_0(M')\).
Thus \(H>4\). The height inequalities for sums and products give
\(h_0(U-U')\le CH\). Since \(M\) is integral outside \(S\),
at some archimedean place or some place over \(S\) we have
\(\log|M|_v\ge H/l\), with absolute values extending the
usual ones on \(\Q\). Indeed the normalised local weights
over these places sum to \(l\). Writing \(u=M'/M\) gives
\[
             |1-u^a|_v\le\exp(BCH-aH/l)
                             <\exp(-aH/(2l)).
\]
Extend this place to an algebraic closure. For some \(a\)-th
root of unity \(\zeta\),
\[
                 |u-\zeta|_v\le4\exp(-aH/(2l)).
\]
At a finite place this follows by factoring \(u^a-1\),
since the roots have distinct reductions. At infinity
take the principal logarithm of \(u^a\) near one and
divide by \(a\) before exponentiating.

If \(u\ne\zeta\), the degree bound \(B\varphi(a)\) and
\(h_0(u-\zeta)\le 2H+\log2\) give
\[
            |u-\zeta|_v\ge\exp(-3B\varphi(a)H),
\]
contrary to the choice of \(a\). Thus \(u=\zeta\) belongs
to the compositum. Any nontrivial such root would give
a primitive \(p\)-th root there for some prime \(p\mid a\)
with \(p-1>B\). We have proved \(M=M'\).

Now \(U=U'\). A nonzero first digit difference would have
height at least \(\mu_S(M)\) by divisibility outside \(S\).
Its height is at most \(h_0(z_1)+h_0(z'_1)+\log2\),
strictly smaller by the common multiplier bound.
Cancel the first digit and divide by \(M\). Repetition
recovers every digit. Finally set
\[
                 J(\mathbf z)=1+q_1q_2(M^a+U).
\]
The opposite signs in an equality of squares are excluded
by reduction above \(q_1\). This proves the lemma.
\end{proof}

In particular, if \(J(\mathbf z)^2\) belongs to a subfield
of the field of the tuple, every coordinate belongs to
that subfield. Apply the lemma to the original tuple and
each conjugate over the subfield. The bound on the degree
is essential to this proof, as is finiteness of \(S\).

\subsection{Two points for each subfield}

\begin{proof}[Proof of Theorem~\ref{th:fields81}]
As in Section~439 of~\cite{Full56} take short integral models
\[
        y^2=x^3+\alpha_i x+\beta_i\quad\text{over }K_i,
        \qquad f_i(t)=t+\alpha_i t^3+\beta_i t^4 .
\]
Choose distinct rational primes \(q_1,q_2>3\) outside \(S\)
of good reduction at every place above them for all these models.
A nonzero \(t\in F\) of positive order everywhere over
these two primes with \(f_i(t)\) a square in \(F\)
belongs to \(K_i\). Indeed a point with abscissa \(1/t\)
differs from each of its conjugates over \(K_i\) by torsion.
The difference reduces to zero in both residue
characteristics, so it vanishes.

Keep the first \(n-1\) source witnesses \(\mathbf u\)
visible. Replace the last witness \(t_0\) by the hidden
root \(w=d(e)t_0\) of its monic equation as in
Section~439 of~\cite{Full56}. Write \(d=d(e)\),
\(\mathbf z=(\mathbf u,w)\), and take
\(k=J(\mathbf z)\) from Lemma~\ref{lem:code81} for
\(b=[F:\Q]\). If a nonzero condition is requested, let
\(I=I(e,\mathbf u,w)\) be its polynomial after substituting
\(w/d\) and clearing a power of \(d\). Otherwise take \(I=1\).

Use a second multiplier \(W=24q_1q_2d\,W_0(e,\mathbf u)\),
independent of \(w\), such that
\[
                \mu_S(W)>\log2+2h_0(k^2)
\]
whenever \(\mathbf u\in A_F^{n-1}\) and \(w\in F\)
is a root of its monic equation. The polynomial root
bound, followed by the height bound for the fixed polynomial
\(J^2\), bounds the right side by an effective constant
times \(1+h_0(e)+\sum_j h_0(u_j)\).
This gives \(W_0\) by Section~431 of~\cite{Full56}.
For ordinary integer arguments \(W\) is a nonzero integer.

Introduce a single visible coordinate \(A\) and two visible
coordinates \(B_i,X_i\) for each \(i\).
Suppressing \(i\) on the right hand side for one curve, put
\begin{equation}\label{eq:pair81}
 a=1+WA,\qquad b'=WB,\qquad j=1+b',\qquad
 t=b'/a,\qquad v=t(k^2+tX/j).
\end{equation}
Here \(a\) is common to all curves. The names \(b_i',j_i,t_i,v_i\) denote the corresponding values.
The denominators \(a,j\) are units over \(q_1,q_2\).
Suppose for now that \(w\in F\) is a root of the monic
equation, so \(w\) is integral outside \(S\), all \(B_i\ne0\) and all
\(f_i(t_i), f_i(v_i)\) are squares in \(F\).
Both \(t_i,v_i\) have positive order over the two chosen primes
and \(v_i/t_i\) reduces to one there. They are nonzero and
belong to \(K_i\).

At each place outside \(S\) dividing \(W\), the order of
\(t_i\) is at least that of \(W\). At this place and its
conjugates over \(K_i\), \(j_i\) is a unit since
\(b_i'=t_i a\) and \(a\) is integral there.
Thus \(v_i/t_i\equiv k^2\bmod t_i\) and the same congruence
holds with \(k^2\) conjugated over \(K_i\). In a normal
closure any nonzero difference would have height at least
\(\mu_S(W)\), contradicting the defining inequality for \(W\).
Consequently \(k^2\in K_i\) for every \(i\).
Lemma~\ref{lem:code81} gives \(\mathbf z\in A_K^n\).

\smallskip\noindent
\emph{Forward lifting.}
Take ordinary integer witnesses, so in particular \(I\ne0\)
and \(k\) is a nonzero rational integer. Fix any integer
\(c\ge1\) with \(\Z+c\mathcal O_F\subseteq R\), which exists
by Section~439 of~\cite{Full56}. Set \(c'=c|I|\).
For each curve in turn choose a nontorsion point \(P\)
over \(K_i\) sufficiently close to the identity at every
place dividing \(c'W\). Write \(T(P)=1/x(P)\), and take
\[
                  t=T(P),\qquad v=T([k]P).
\]
Arrange \(t\equiv0\bmod(c'W)^2\) locally at all these places.
The abscissas of these nonzero multiples have poles over
\(q_1\), so both reciprocals are defined and nonzero.

At every place of positive order on \(t\) we claim
\begin{equation}\label{eq:local81}
                          v/t\equiv k^2\bmod t^2 .
\end{equation}
For the short model the formal parameter \(z=-x/y\)
satisfies \(t=z^2+O(z^6)\) as a power series. Hence
\(x=z^{-2}+O(z^2)\), \(y=-x/z\), and the invariant
differential \(dx/(2y)\) is \((1+O(z^4))\,dz\).
In characteristic zero its integral with zero constant
term is the formal logarithm. It follows that
\([k](z)=kz+O(z^5)\). The multiplication series has
integral coefficients by the formal group of the integral
Weierstrass model. The logarithm was used only to determine
its initial coefficients. Substitution proves
\eqref{eq:local81}, also at two and at bad reduction.
In particular \(D_i=(v_i/t_i-k^2)/t_i\) is integral at every
positive place of \(t_i\) and divisible there by \(t_i\).

\smallskip\noindent
\emph{One common scale.}
We make the points compatible by a successive choice.
Let \(\mathcal E_i\) be the finite set of places of \(F\)
where \(t_i\) or \(D_i\) has a pole. Each such place has
nonpositive order on \(t_i\). When choosing the point for
curve \(i\), also require \(t_i\) to have positive order at
every place in \(\bigcup_{h<i}\mathcal E_h\). This is possible
by imposing formal neighbourhoods at the places of \(K_i\)
below them and taking a common multiple. By
\eqref{eq:local81} the sets \(\mathcal E_i\) are then pairwise
disjoint. They avoid all places dividing \(c'W\).

Use \(G\) from Section~439 of~\cite{Full56}, with its two
relatively prime linear slopes, each prime to \(d\) and to
every prime of \(S\). Put \(T_*=\prod_i t_i\).
Outside the union of the \(\mathcal E_i\), at every finite
place where \(T_*\) has positive order, impose
\[
            a\equiv1+WA_0\bmod c'WT_*,
       \qquad G(A_0+t_0)\equiv0\bmod c'T_* .
\]
A common rational integer \(A_0\) works by lifting one
linear factor with unit slope at each underlying prime to
the maximum precision needed there. At a place in
\(\mathcal E_i\), take \(a\) sufficiently close to \(-1/t_i\).
This target is integral there. We require \(b_i'=t_i a\)
to be integral and \(j_i=1+b_i'\) to have sufficiently high
order that both \(j_iD_i\) and \(j_i/T_*\) are integral.
All \(t_h,D_h\) with \(h\ne i\) are integral there.
The Chinese remainder theorem gives such an \(a\in\mathcal O_F\),
with no requirement that it belong to any \(K_i\).

Now
\[
        A=(a-1)/W,\qquad B_i=t_i a/W,\qquad X_i=j_iD_i
\]
are integral and satisfy \eqref{eq:pair81}. At all places
dividing \(c'\) we have \(A\equiv A_0\) and \(B_i,X_i\equiv0\)
modulo \(c'\). Moreover
\[
       \frac{a^rG(A+t_0)\prod_i j_i}{\prod_i B_i}
             =\frac{W^rG(A+t_0)\prod_i j_i}{T_*}
                          \in c'\mathcal O_F .
\]
Outside the exceptional sets this follows from the two
congruences and integrality. At an exceptional place the
single factor \(j_i\) clears the entire denominator. This
factor cannot vanish globally because it reduces to one
over \(q_1\).

\smallskip\noindent
\emph{One determinant.}
Hide \(w\), a primitive integral generator \(\theta\) of
\(F/\Q\), and the \(2r\) scaled square roots of
\(f_i(t_i), f_i(v_i)\) as in Section~439 of~\cite{Full56}.
More explicitly, express all the model coefficients as
rational polynomials in \(\theta\). Scale each root by
a fixed integer times a sufficiently large power of \(a j_i\)
to give monic quadratic equations with integer polynomial
right sides. The integer and powers are chosen before any
specialisation. The scaling factors are nonzero. Write
\(s_1,\ldots,s_{2+2r}\) for these hidden entries including
\(w,\theta\), and \(B_*=\prod_i B_i\).

With one last visible coordinate \(Y\), take the determinant
of multiplication by
\[
 d^2\left[
 I B_*\left(Y-\sum_{\nu=1}^{2+2r}\mathcal L^\nu s_\nu\right)
             -a^rG(A+w/d)\prod_{i=1}^r j_i\right]
\]
in the finite free algebra of the successive monic equations.
Here \(\mathcal L=B_*L_0\) for a sufficiently large
height multiplier \(L_0\) in the visible arguments other
than \(Y\). The prefactor clears denominators and this is
one integer polynomial in the input and \(n-1+(1+2r)+1\)
witnesses.

Vanishing after specialisation gives a common branch in
an algebraic closure, also for repeated roots.
On that branch \(I B_*\ne0\). Otherwise a factor of \(G\)
would vanish and \(A+w/d=-1/c_j\) for one of its slopes
\(c_j\). This contradicts integrality at a prime dividing
\(c_j\), outside \(S\) and prime to \(d\).
All hidden entries belong to \(F\) by the height separation
in Section~439 of~\cite{Full56}. Indeed the quotient
\[
             \frac{a^rG(A+w/d)\prod_i j_i}{I B_*}
\]
and the hidden entries have heights bounded by a fixed
effective multiple of one plus the sum of the visible
heights excluding \(Y\). Subtracting a conjugate equation
over \(F\) which changes any entry would give a nonzero
polynomial in \(\mathcal L\) with coefficients of the same
height bound up to a constant. The height cost of \(B_*\)
is at most the sum of the heights of the \(B_i\).
Thus \cite[(1216)]{Full56} makes such an equation impossible.

The hidden entries are integral outside \(S\) by monicity.
The recovered generator permits one inverse automorphism
of \(F\) on the solution in \(A_F\) restoring all the intended
models simultaneously. The displayed quotient belongs to
\(A_F\). At a prime outside \(S\) dividing \(d\), \(a\) and all the \(j_i\)
are units. A pole of \(w/d\) would give a pole in every
factor of \(G\), which division by the integral \(I B_*\)
cannot remove. Thus \(w/d\in A_F\).
The two-point argument now gives \(\mathbf z\in A_K^n\),
hence \(w/d\in A_K\). The recovered source solution has
\(I\ne0\), as required.

Conversely the lifts above make the displayed quotient
an element of \(c\mathcal O_F\), since \(c'=c|I|\).
All the scaled roots and the chosen generator are integral.
The factor \(B_*\) in \(\mathcal L\) puts the translated
sum in \(c\mathcal O_F\) as well, giving the required \(Y\).
The other visible entries lie in \(\Z+c\mathcal O_F\).
This proves simultaneous validity over all the stated \(R\).
For quadratic steps the effective choice of curves is the
one at the end of Section~439 of~\cite{Full56}, using
\cite[Theorems~1.2 and 1.5]{Zywina78} separately over the
fields \(K_i\).
\end{proof}

\subsection{Consequences for number fields}

\begin{corollary}\label{cor:quartic81}
In Corollary~439.2 of~\cite{Full56} the respective bounds
\(12,10,11\) can be replaced by \(11,9,10\), under the same
input assumptions in each case. The bound \(16\) in
Corollary~439.3 of~\cite{Full56} becomes \(15\).
\end{corollary}
\begin{proof}
Use the same sources and degree preparations over the
quadratic subfield, with \(r=1\) in Theorem~\ref{th:fields81}.
\end{proof}

\begin{corollary}\label{cor:involutions81}
Suppose \(F/\Q\) is finite Galois and its group is generated
by \(r\ge1\) involutions. Under the source assumptions of
Theorem~315.3 of~\cite{Full56} for nonempty \(S\), and the
five-variable representation of~\cite{SX} for empty \(S\),
each computably enumerable subset of \(\mathbb N\) has a
representation with \(6+2r\) witnesses simultaneously over
all the rings \(R\) in Theorem~\ref{th:fields81}.
For \(S=\varnothing\), the published input
\cite[Theorem~1.1(ii)]{Sun21} gives \(11+2r\) witnesses
over all orders without either source assumption.
\end{corollary}
\begin{proof}
Take the fixed fields of the individual involutions.
They have intersection \(\Q\) and each step to \(F\)
is quadratic. Use the source over \(A_\Q\), with ordinary
integer witnesses at affirmative inputs. As in
Corollary~439.2 of~\cite{Full56} one may pad the input
and choose a primitive direction to arrange the leading
coefficient condition. In the published ten-variable case
carry the required nonzero coordinate through this change
as the extra nonzero polynomial allowed in
Theorem~\ref{th:fields81}.
\end{proof}

For example a dihedral Galois group is generated by two
reflections, giving \(10\) witnesses with the five-variable
source, independently of the degree. For a symmetric group
on \(m\ge3\) letters, two reflections of an \(m\)-gon give
an \(m\)-cycle and one adjacent transposition completes a
generating set. The corresponding bound is \(12\).
The uniformity concerns the subrings for a fixed \(F,S\).
The equations may depend on the field. No seven-variable
result over all quadratic fields follows from this argument.

The finite checks in \path{checks/check_fields81.py} distinguish
three tests. They enumerate a small leading-power model over
\(\Q(\sqrt2)\), test \eqref{eq:local81} at two on
\(y^2=x^3+2\sqrt2\,x+8\) at the point
\((1/4,1/8+2\sqrt2)\), and verify a common scale with two
sets of exceptional primes. The last test uses prescribed
local ratios. Only the middle test uses actual elliptic points.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}